\documentclass[11pt]{article}
\usepackage{research-paper}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newcommand{\N}{\mathbb{N}_0}
\newcommand{\peb}{\pi}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ecc}{\operatorname{ecc}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\Can}{\operatorname{Can}}
\newcommand{\Steps}{\operatorname{Steps}}
\newcommand{\Solves}{\operatorname{Solves}}
\newcommand{\Choice}{\mathcal{C}}
\newcommand{\Labels}{\mathcal{L}}
\newcommand{\Sources}{\mathcal{S}}
\newcommand{\Fits}{\operatorname{fits}}
\newcommand{\Covers}{\operatorname{covers}}
\newcommand{\EndsAt}{\operatorname{endsAt}}
\newcommand{\Priv}{\operatorname{priv}}
\newcommand{\Hop}{\operatorname{Hop}}
\newcommand{\Height}{\operatorname{ht}}
\hypersetup{
  pdftitle={A counterexample to the target pebbling conjecture},
  pdfauthor={William Lundberg},
  pdfsubject={Target pebbling on graphs and formal verification in Lean 4},
  pdfkeywords={graph pebbling, Target Pebbling Conjecture, Strong Target Conjecture, target distributions, weight functions, formal verification, MSC 2020 05C57, 05C35, 68V20}
}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,decorations.pathreplacing,shapes.geometric}

\definecolor{TPink}{HTML}{223850}
\definecolor{TPteal}{HTML}{00675E}
\definecolor{TPochre}{HTML}{954312}
\definecolor{TPred}{HTML}{962A41}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Question}
\theoremstyle{remark}

\title{A counterexample to the target pebbling conjecture}
\author{William Lundberg\thanks{Independent Researcher, Sweden. Email: \href{mailto:wiam.lund@gmail.com}{\texttt{wiam.lund@gmail.com}}.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Herscovici, Hester, and Hurlbert conjectured that among all pebbling targets of a given positive size on a connected graph, the maximum pebbling number is attained by a target supported on one vertex. We disprove this conjecture and its strong form. The smallest example in this paper has $92$ vertices, $493$ edges and diameter $10$. Every configuration of $2{,}159$ pebbles can deliver two pebbles to any prescribed vertex, yet a configuration of $2{,}160$ pebbles cannot deliver one pebble to each of two specified vertices simultaneously. We give three infinite families of counterexamples. In the nine-source family the additive gap grows at least exponentially in the diameter, and the lower limit of the ratio of the split and stacked thresholds is at least $18/17$. We formalize these results in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Is it harder to place two pebbles on one prescribed vertex or to place one pebble on each of two prescribed vertices? The two-pebble case of the Target Conjecture of Herscovici, Hester, and Hurlbert predicts that some single vertex is at least as hard as any given pair. We construct a graph in which one pair is harder than \emph{every} single vertex.

Let $G=(V,E)$ be a finite, nonempty, connected simple graph~\cite{Diestel2017}. A \emph{configuration} (or \emph{board}) $C:V\to\N$ assigns pebbles to the vertices. A move removes two pebbles from a vertex and places one on a neighbor. A configuration \emph{solves} a target $D:V\to\N$ if a finite sequence of moves leaves at least $D(v)$ pebbles on each vertex $v$ simultaneously. Write $|C|=\sum_{v\in V}C(v)$ for the size of $C$ and $e_v$ for the configuration with a single pebble at $v$.

The target pebbling number $\peb(G,D)$ is the least $m$ such that every configuration of $m$ pebbles solves $D$. Following Herscovici, Hester, and Hurlbert~\cite{HHH2013}, we compare stacks of $t$ pebbles with arbitrary targets of size $t$. Write
\begin{equation}\label{eq:pebbling-numbers}
\peb_t(G)=\max_{r\in V}\peb(G,te_r),
\qquad
\peb(G,t)=\max_{\substack{D:V\to\N\\ |D|=t}}\peb(G,D).
\end{equation}
These are the $t$-fold and arbitrary $t$-target pebbling numbers, respectively. Since every stack is a target of size $t$, we have $\peb_t(G)\le\peb(G,t)$. In 2009 Herscovici, Hester, and Hurlbert conjectured equality for every $G$ and every $t\ge1$~\cite[Conj.~7.1 in the first version, later Conj.~3.1]{HHH2013}. Equality can fail for $t=2$.

\begin{theorem}[A split target harder than every stack]\label{thm:main}
There is a connected simple graph $G$ with $914$ vertices, $27{,}925$ edges and diameter $16$, and distinct vertices $X,Y$, with the following properties. Put $D=e_X+e_Y$. A configuration $C^*$ of $134{,}400$ pebbles fails to solve $D$, although every configuration of that size or larger solves $2e_r$ for each prescribed vertex $r$. In particular,
\[
  \peb_2(G)=\max_{r\in V}\peb(G,2e_r)\le134{,}400<\peb(G,D)\le\peb(G,2).
\]
\end{theorem}

We begin with the $914$-vertex graph to separate the roles of the row, column and private lanes. Section~\ref{subsec:twelve} extends this construction to two families. In Section~\ref{subsec:grid} we replace the three blocks of sources with a single $3\times3$ grid. This gives a third family, including the $92$-vertex example in Corollary~\ref{cor:grid-small}.

\subsection{Four formulations of the conjecture}\label{subsec:main-result}

Graph pebbling grew out of a problem in additive number theory. Chung~\cite{Chung1989} determined the pebbling number of the hypercube. For background, see~\cite{Hurlbert1999,Hurlbert2013,HK2021}.

We call $|C|$ the \emph{mass} of the board $C$. A target distribution $D$ is also called a \emph{demand}. Its support is $\supp(D)=\{v\in V:D(v)>0\}$. A legal move $C\to C'$ along $xy\in E$ has the form $C=R+2e_x$, $C'=R+e_y$ for some board $R$. Write $\Steps(C,Z)$ if zero or more such moves take $C$ to $Z$, and $\Solves(C,D)$ if $\Steps(C,Z)$ for some $Z\ge D$ coordinatewise. The sequence may depend on the target. By monotonicity, the definition of $\peb(G,D)$ is unchanged if we consider all boards of size at least $m$.

By~\eqref{eq:pebbling-numbers}, the conjectured equality implies that every nonzero demand $D$ satisfies
\begin{equation}\label{eq:weak-target}
  \peb(G,D)\le \peb_{|D|}(G).
\end{equation}
Conversely, taking the maximum over all demands of mass $t$ in~\eqref{eq:weak-target} gives the conjectured equality. Hurlbert and Seddiq~\cite[Conj.~1]{HurlbertSeddiq2024} state this fixed-demand version. It is also called the \emph{Weak Target Conjecture}. Alc\'on and Hurlbert~\cite[Conjs.~2 and~3]{AlconHurlbert2023} give the weak form and propose a \emph{Strong Target Conjecture} with a correction for the number of occupied target vertices,
\begin{equation}\label{eq:strong-target}
  \peb(G,D)+|\supp(D)|\le \peb_{|D|}(G)+1.
\end{equation}
Adauto, Bardenova, Bidav, and Hurlbert restate both versions~\cite[Conjs.~9 and~10]{AdautoBBH2026}. Table~\ref{tab:conjectures} distinguishes the four formulations. The first three are equivalent. The last implies all three because $|\supp(D)|\ge1$.

The weak inequality holds for complete graphs, cycles, hypercubes and trees~\cite[Thms.~7.4--7.5 in v1]{HHH2013}, and for $2$-paths and Kneser graphs $K(m,2)$ with $m\ge5$~\cite{HurlbertSeddiq2024}. Alc\'on and Hurlbert proved the strong inequality for trees and powers of paths~\cite[Thms.~4 and~5]{AlconHurlbert2023}. An unrefereed note~\cite{Routing2026} gives a disjoint-path argument for the strong bound on joins. Adauto et~al.~\cite[Thms.~11 and~12]{AdautoBBH2026} describe extremal configurations and algorithms on trees. For related two-target parameters, see~\cite{LLD2025a,LLD2025b}.

\begin{table}[ht]\setlength{\belowcaptionskip}{5pt}
\centering\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.2}
\caption{One counterexample to four formulations. Here $t=|D|=|\supp(D)|=2$. The prediction in each row fails by Theorem~\ref{thm:main}.}\label{tab:conjectures}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Formulation & Source and conjecture & Prediction for $G$ \\
\midrule
Original equality & \cite[Conj.~3.1]{HHH2013} & $\peb(G,2)=\peb_2(G)$\\
Fixed demand & \cite[Conj.~1]{HurlbertSeddiq2024} & $\peb(G,D)\le\max_r\peb(G,2e_r)$\\
Weak & \cite[Conj.~2]{AlconHurlbert2023}, \cite[Conj.~9]{AdautoBBH2026} & $\peb(G,D)\le\peb_2(G)$\\
Strong & \cite[Conj.~3]{AlconHurlbert2023}, \cite[Conj.~10]{AdautoBBH2026} & $\peb(G,D)\le\peb_2(G)-1$\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Idea of the construction}\label{subsec:overview}
Gu~\cite{Gu2026} combines layered cliques and set systems with an obstruction at the last move in a Cartesian product. Appozai~\cite[Papers B and F]{Appozai2026} uses layered incidence graphs for Cartesian squares and studies disjoint deliveries to two targets. Here we compare two demands on the same graph. The key is to give the two terminals different choices of routes.

Arrange twelve sources in three $2\times2$ blocks. A row path leading to $X$ can accept supply from one whole block and one row of each remaining block. A column path to $Y$ chooses its own free block and one column in each other block. Two row paths to $X$ can share the heaviest block and choose complementary rows elsewhere. The same argument works with columns for $Y$. The shared block lets us balance the supply between the two deliveries.

For a row path and a column path, at least one block is free for neither. The unchosen row and column meet at a source missed by both. We choose a weight function \emph{after} identifying this source from the last move of each delivery. The fact that the deliveries use disjoint initial pebbles then forces more weight than the starting configuration contains. Figure~\ref{fig:proof-architecture} shows the incidences. For the use of weight functions in pebbling, see~\cite{Hurlbert2017}.
\begin{figure}[ht]
\centering
\resizebox{0.98\linewidth}{!}{%
\begin{tikzpicture}[
  font=\small, text=TPink,
  group/.style={circle,draw=#1,fill=#1!8,text=#1,minimum size=8.1mm,
                line width=.72pt,inner sep=0pt,font=\small\bfseries},
  edge/.style={draw=#1,line width=.9pt},
  number/.style={fill=white,inner sep=1.6pt,font=\footnotesize},
  layer/.style={font=\footnotesize\bfseries}]
  \foreach \x/\k in {3.35/1,5.05/2,10.05/14,11.75/15}{
    \filldraw[fill=TPink!4,draw=TPink!22,rounded corners=5pt]
      (\x-.57,-1.92) rectangle (\x+.57,1.92);
    \node[layer] at (\x,2.32) {$\k$};
    \node[group=TPteal] (row\k) at (\x,1.32) {24};
    \node[group=TPink] (priv\k) at (\x,0) {12};
    \node[group=TPochre] (col\k) at (\x,-1.32) {24};
  }
  \node[layer] at (.80,2.32) {Layer $0$};
  \node[layer] at (7.55,2.32) {Layers $3$--$13$};
  \node[layer] at (14.30,2.32) {Layer $16$};
  \node[group=TPink] (S) at (.80,0) {12};
  \node[group=TPteal] (X) at (14.30,1.32) {$X$};
  \node[group=TPochre] (Y) at (14.30,-1.32) {$Y$};
  \draw[edge=TPink] (X) -- (Y);
  \foreach \id/\col/\name in {row/TPteal/Row labels,priv/TPink/Private labels,col/TPochre/Column labels}{
    \draw[edge=\col] (\id1) -- (\id2);
    \draw[edge=\col,dash pattern=on 3pt off 2.5pt] (\id2) --
      node[fill=white,inner xsep=5pt,font=\small\bfseries,text=\col] {\name} (\id14);
    \draw[edge=\col] (\id14) -- (\id15);
  }
  \draw[edge=TPteal] (S) -- node[number] {$192$} (row1);
  \draw[edge=TPink] (S) -- node[number] {$12$} (priv1);
  \draw[edge=TPochre] (S) -- node[number] {$192$} (col1);
  \draw[edge=TPteal] (row15) -- node[number] {$24$} (X);
  \draw[edge=TPink] (priv15) -- node[number] {$12$} (X);
  \draw[edge=TPink] (priv15) -- node[number] {$12$} (Y);
  \draw[edge=TPochre] (col15) -- node[number] {$24$} (Y);
  \node at (.80,-2.36) {Sources};
  \node at (7.55,-2.36) {Interior layers, each a clique $K_{60}$};
  \node at (14.30,-2.36) {Terminals};
\end{tikzpicture}%
}
\caption{The layers of $G$. Numbers inside circles count vertices. Numbers on the outer links count edges between groups. Each layer is a clique. Consecutive interior layers match identical labels, with dashes indicating the omitted layers.}\label{fig:proof-architecture}
\end{figure}

The main results have been formally verified in Lean~4. For the Lean sources, verification scripts and a guide matching the results to their Lean declarations, see\newline\mbox{\url{https://github.com/wlundberg/target-pebbling-lean4/releases/tag/v1.0.0}}.

\needspace{9\baselineskip}
\section{Construction of the 914-vertex graph}\label{sec:construction}

\begin{definition}[Sources, choices, labels, and vertices]\label{def:graph-objects}
Identify $0,1$ with \code{false}, \code{true} in the formalization. We use four finite sets.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item The \emph{source set} is $\Sources := \{0,1,2\}\times\{0,1\}\times\{0,1\}$ of cardinality $|\Sources|=12$. A source $s=(b,r,c)\in\Sources$ lies in \emph{block} $b\in\{0,1,2\}$, \emph{row} $r\in\{0,1\}$, and \emph{column} $c\in\{0,1\}$.
\item The \emph{choice parameter set} is $\Choice := \{0,1,2\}\times\{0,1\}^{\{0,1,2\}}$ of cardinality $|\Choice|=3\cdot 2^3=24$. For a terminal index $a\in\{0,1\}$, a choice $p=(f,\sigma)\in\Choice$, and a source $s=(b,r,c)\in\Sources$, define the predicate
\[
\Fits(a,(f,\sigma),(b,r,c)) \;\iff\; b=f \;\lor\;
\begin{cases}
r = \sigma(b) & \text{if } a=0,\\
c = \sigma(b) & \text{if } a=1.
\end{cases}
\]
The free block $f$ contributes all four of its sources. For $a=0$ the choice adds one row of each remaining block. For $a=1$ it adds one column of each remaining block. Either way, the label covers eight sources. The value of $\sigma(f)$ does not affect coverage. We keep all $24$ choices here and remove the redundancy in Section~\ref{sec:audit}.
\item The \emph{label set} is the disjoint union $\Labels := (\{0,1\}\times\Choice)\sqcup\Sources$ of cardinality $|\Labels|=2\cdot 24+12=60$. Elements $(0,p)$ are \emph{row labels}, elements $(1,p)$ are \emph{column labels}, and elements $\Priv(t)$ ($t\in\Sources$) are \emph{private labels}. Define source coverage and terminal service by
\[
\begin{aligned}
\Covers(\ell,s) &\iff
\begin{cases}
\Fits(a,p,s) & \text{if } \ell=(a,p),\\
s=t & \text{if } \ell=\Priv(t),
\end{cases}\\[3pt]
\EndsAt(\ell,a) &\iff
\begin{cases}
a'=a & \text{if } \ell=(a',p),\\
\text{true} & \text{if } \ell=\Priv(t).
\end{cases}
\end{aligned}
\]
\item The \emph{vertex set} is the disjoint union
\[
V \;:=\; \Sources \;\sqcup\; \bigl(\{0,1,\dots,14\}\times\Labels\bigr) \;\sqcup\; \{X,Y\},
\]
where $X$ and $Y$ have indices $0$ and $1$, respectively. The sources form layer~$0$, the sites $(i,\ell)$ with fixed $i$ form layer~$i+1$, and the terminals form layer~$16$. The $15$ sites with fixed label $\ell$ form its \emph{lane} (or \emph{column}).
\end{enumerate}
\end{definition}

\begin{definition}[Adjacency, losing board, and target demand]\label{def:graph-edges}
The six families below define the undirected edges. The formalization uses nine adjacency clauses, with both orientations of each edge between layers.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item \emph{(Layer-$0$ clique)} $s\sim t$ for all distinct $s,t\in\Sources$.
\item \emph{(Layer-$16$ clique)} $X\sim Y$.
\item \emph{(Interior layer cliques)} $(i,\ell)\sim(i,m)$ for every $i\in\{0,\dots,14\}$ and all distinct $\ell,m\in\Labels$.
\item \emph{(Bottom incidence edges)} $s\sim(0,\ell)$ whenever $s\in\Sources$, $\ell\in\Labels$, and $\Covers(\ell,s)$.
\item \emph{(Vertical lane edges)} $(i,\ell)\sim(i+1,\ell)$ for every $i\in\{0,\dots,13\}$ and every $\ell\in\Labels$.
\item \emph{(Top incidence edges)} $(14,\ell)\sim X$ whenever $\EndsAt(\ell,0)$, and $(14,\ell)\sim Y$ whenever $\EndsAt(\ell,1)$.
\end{enumerate}
Define the \emph{losing configuration} $C^*:V\to\N$ and the \emph{split target distribution} $D:V\to\N$ by
\[
C^*(v) \;:=\;
\begin{cases}
11{,}200 & \text{if } v\in\Sources,\\
0 & \text{if } v\notin\Sources,
\end{cases}
\qquad
D \;:=\; e_X + e_Y.
\]
\end{definition}

\begin{proposition}[Basic properties of $G$, $C^*$, and $D$]\label{prop:graph-basic}
The following properties hold for $G$ and the two boards of Definition~\ref{def:graph-edges}.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item $G$ is simple (irreflexive and symmetric) of exact order $|V|=12+15\cdot 60+2=914$.
\item $G$ is connected.
\item $|C^*|=12\cdot 11{,}200=134{,}400$, $|e_v|=1$ for every $v\in V$, $|te_v|=t$ for every $t\in\N$ and $v\in V$, $2e_v=e_v+e_v$, $|D|=2$, and $|\supp(D)|=2$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Edges between layers have distinct endpoints. The within-layer rules explicitly exclude loops, and adjacency is symmetric by construction. Counting the three types of vertex gives $12+15\cdot60+2=914$.

(2) Fix $s_0=(0,0,0)$ and follow its private column, which connects $s_0$ to both terminals. Every source is equal or adjacent to $s_0$. Every interior vertex is equal or adjacent to the vertex of that column in the same layer. Hence all vertices belong to one connected component.

(3) Summing over the twelve sources gives $|C^*|=12\cdot11{,}200$. The remaining identities follow by summing the unit boards and observing that $X\ne Y$.
\end{proof}

\begin{proposition}[Geometry of the witness]\label{prop:geometry}
The graph has $27{,}925$ edges, diameter $16$ and radius $9$. The degrees and eccentricities are given in Table~\ref{tab:graph-structure}.
\end{proposition}
\begin{proof}
A source is covered by $16$ row labels ($8$ with its own block free and $4$ for each other free block), $16$ column labels and its private label. Its degree is therefore $11+33=44$. Each terminal has $24+12$ incident labels and one terminal neighbor. A site has $59$ neighbors in its layer, one vertical neighbor for each adjacent interior layer, and the incidences in Definition~\ref{def:graph-edges} at the two ends. Counting the clique, bottom, vertical and top edges gives
\[
|E(G)| \;=\; \binom{12}{2} + 15\binom{60}{2} + \binom{2}{2} + (48\cdot 8 + 12\cdot 1) + 14\cdot 60 + (48\cdot 1 + 12\cdot 2) \;=\; 27{,}925.
\]
Every edge changes the physical layer by at most one. A source reaches either terminal in exactly $16$ steps along its private column. Two interior vertices at indices $i,j$ are at distance at most $|i-j|+1$ by changing columns once.

For a site $(i,\ell)$ the greatest distance to a source is $i+2$. Indeed, a private column followed by at most one change of label suffices. Some source is missed by $\ell$, and a path of length $i+1$ from that source would have to ascend at every step in column $\ell$, which is impossible. The greatest distance to a terminal is $14-i+\delta_\ell$, where $\delta_\ell=1$ for private labels and $2$ otherwise. One can ascend to a served terminal and, if necessary, cross the terminal edge. A shortest path to an unserved terminal must use at least one step that does not ascend. Since the bound for all other sites is at most $\max(i,14-i)+1$, we obtain
\[
  \ecc_G(i,\ell)=\max\{i+2,\,14-i+\delta_\ell\}.
\]
Thus all distances are at most $16$. Each site with $i\le6$ is at distance at least $9$ from a terminal, and for $i\ge7$ some source is at distance at least $9$. Sites at $i=7$ attain eccentricity $9$.
\end{proof}

\begin{table}[ht]\setlength{\belowcaptionskip}{5pt}
\centering\footnotesize
\renewcommand{\arraystretch}{1.12}
\caption{Degrees and eccentricities in $G$. The middle row gives the range over layers $2$ through $14$. The last two columns count neighbors in adjacent layers.}\label{tab:graph-structure}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Vertex class & Layer & Count & Degree & Eccentricity & Below & Above\\
\midrule
Source & $0$ & $12$ & $44$ & $16$ & $0$ & $33$ \\
Row or column & $1$ & $48$ & $68$ & $16$ & $8$ & $1$ \\
Private & $1$ & $12$ & $61$ & $15$ & $1$ & $1$ \\
All labels & $2$--$14$ & $780$ & $61$ & $9$--$15$ & $1$ & $1$ \\
Row or column & $15$ & $48$ & $61$ & $16$ & $1$ & $1$ \\
Private & $15$ & $12$ & $62$ & $16$ & $1$ & $2$ \\
Terminal & $16$ & $2$ & $37$ & $16$ & $36$ & $0$ \\
\bottomrule
\end{tabular*}
\end{table}

Figure~\ref{fig:block-geometry} compares choices for a stack with choices for the split target.

\begin{figure}[ht]
\centering
\resizebox{0.96\linewidth}{!}{%
\begin{tikzpicture}[
  font=\small,text=TPink,
  cell/.style={minimum width=1.31cm,minimum height=.62cm,inner sep=0pt,line width=.5pt},
  shared/.style={cell,draw=TPink!50,fill=TPink!9,text=TPink},
  first/.style={cell,draw=TPteal!55,fill=TPteal!11,text=TPteal},
  second/.style={cell,draw=TPochre!55,fill=TPochre!12,text=TPochre},
  missed/.style={cell,draw=TPred,fill=TPred,text=white},
  sub/.style={font=\footnotesize},
  tag/.style={anchor=west,font=\small\bfseries}]
  \foreach \x/\b/\a/\c in {4.10/0/{Heaviest, shared}/{Free for $X$},
                8.15/1/{Opposite rows}/{Free for $Y$},12.20/2/{Opposite rows}/{Neither free}}{
    \node[font=\small\bfseries] at (\x,2.73) {Block $\b$};
    \node[sub] at (\x,2.16) {\a};
    \node[sub] at (\x,-.26) {\c};
  }
  \draw[TPink!30,line width=.45pt] (0,.26) -- (13.77,.26);
  \node[tag,text=TPteal] at (0,1.50) {(a) Stack};
  \node[anchor=west] at (0,.94) {$2e_X$};
  \node[tag,text=TPred] at (0,-.92) {(b) Split};
  \node[anchor=west] at (0,-1.48) {$e_X+e_Y$};
  \foreach \k in {0,1}{
    \foreach \j in {0,1}{
      \node[shared] at (3.4+1.4*\j,1.50-.70*\k) {$p,q$};
    }
    \node[first]  at (7.45+1.4*\k,1.50) {$p$};
    \node[second] at (7.45+1.4*\k, .80) {$q$};
    \node[second] at (11.5+1.4*\k,1.50) {$q$};
    \node[first]  at (11.5+1.4*\k, .80) {$p$};
    \node[shared] at (3.40,-.92-.70*\k) {$X,Y$};
    \node[first]  at (4.80,-.92-.70*\k) {$X$};
    \node[shared] at (7.45+1.4*\k,-.92) {$X,Y$};
    \node[second] at (7.45+1.4*\k,-1.62) {$Y$};
  }
  \node[shared] at (11.50,-.92) {$X,Y$};
  \node[first]  at (12.90,-.92) {$X$};
  \node[second] at (11.50,-1.62) {$Y$};
  \node[missed] at (12.90,-1.62) {$s^*$};
\end{tikzpicture}%
}
\caption{Each cell represents one source. In (a), rows in blocks $1$ and $2$ are ordered by nonincreasing mass. The choices $p,q$ share block $0$ and take opposite rows elsewhere. In (b), the row choice for $X$ and the column choice for $Y$ both miss $s^*=(2,1,1)$. Two symbols in a cell indicate eligibility for either choice.}\label{fig:block-geometry}
\end{figure}

\needspace{9\baselineskip}
\section{Why the split target fails}\label{sec:lower}

To control arbitrary legal move sequences---including sideways moves within cliques and backward moves toward lower layers---we equate simultaneous pair solvability with disjoint single-pebble derivation trees.

\begin{definition}[Single-pebble derivation trees]\label{def:can}
For a board $C$ and a vertex $v$, define $\Can(C,v)$ as the least relation closed under the following two rules.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item \emph{(Base)} If $C(v)\ge 1$, then $\Can(C,v)$.
\item \emph{(Join)} If $xy\in E$, $A+B\le C$ coordinatewise, $\Can(A,x)$, and $\Can(B,x)$, then $\Can(C,y)$.
\end{enumerate}
\end{definition}

We collect the basic compositional properties of $\Can$, $\Steps$, and $\Solves$ before establishing the pair-delivery equivalence.

\begin{lemma}[Legal moves and derivations]\label{lem:moves-basic}
The following statements hold for all boards $A,B,C,D,Z$, vertices $x$ and integers $m\ge0$.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item \emph{(Monotonicity of $\Can$)} If $\Can(A,x)$ and $A\le B$, then $\Can(B,x)$.
\item \emph{(Transitivity and framing of $\Steps$)} If $\Steps(C,D)$ and $\Steps(D,Z)$, then $\Steps(C,Z)$. For any remainder board $R$, $\Steps(A,B)$ implies $\Steps(R+A,R+B)$.
\item \emph{(Realizing a derivation tree)} If $\Can(A,x)$, then there exists $R:V\to\N$ such that $\Steps(A,R+e_x)$.
\item \emph{(Monotonicity and exact thresholds)} If $\Solves(A,D)$ and $A\le C$, then $\Solves(C,D)$. Consequently, every configuration of mass at least~$m$ solves $D$ if and only if every configuration of mass exactly~$m$ solves $D$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Immediate from the two constructors of Definition~\ref{def:can}, using transitivity of $\le$ in the join clause.

(2) Concatenation gives transitivity. For framing, induct on the sequence length. The empty case is immediate. After a move from $T+2e_u$ to $T+e_v$, the induction hypothesis frames the remaining sequence to give $\Steps((R+T)+e_v,R+Z)$. Prepend the same move from $(R+T)+2e_u$.

(3) We first observe that if $A+B\le C$ and there exist $P,Q$ with $\Steps(A,P+e_x)$ and $\Steps(B,Q+e_y)$, then writing $C=R_0+A+B$ (with $R_0:=C-A-B\ge 0$) and framing the first sequence by $B$ and the second by $P+e_x$ yields
\[
\Steps\bigl(A+B,\; P+e_x+B\bigr) \quad\text{and}\quad \Steps\bigl(P+e_x+B,\; P+e_x+Q+e_y\bigr),
\]
so transitivity and framing by $R_0$ give $\Steps(C,(R_0+P+Q)+e_x+e_y)$. Now (3) follows by induction on $\Can(A,x)$. If $A(x)\ge 1$, then $A=(A-e_x)+e_x$ gives the zero-step sequence $\Steps(A,(A-e_x)+e_x)$. If $\Can(C,y)$ arises from $xy\in E$, $A+B\le C$, $\Can(A,x)$, and $\Can(B,x)$, the inductive hypotheses and the combination step yield $\Steps(C,R+2e_x)$ for some $R$, and appending the single legal move $x\to y$ gives $\Steps(C,R+e_y)$.

(4) If $A\le C$ and $\Steps(A,Z)$ with $D\le Z$, writing $C=(C-A)+A$ and framing yields $\Steps(C,(C-A)+Z)$ with $D\le Z\le (C-A)+Z$, so $\Solves(C,D)$. For the threshold equivalence, the forward implication is trivial. Conversely, if $|C|\ge m$, extracting a subboard $A\le C$ of mass $|A|=m$ (Lemma~\ref{lem:split-board}(1) below, proved independently) gives $\Solves(A,D)$ and hence $\Solves(C,D)$.
\end{proof}

\begin{theorem}[Disjoint derivations for two pebbles]\label{thm:solves-pair}
For every board $C:V\to\N$ and any two possibly equal vertices $x,y\in V$,
\[
\Solves(C,\,e_x+e_y) \;\iff\; \exists\, A,B:V\to\N,\quad A+B\le C \;\land\; \Can(A,x) \;\land\; \Can(B,y).
\]
\end{theorem}
\begin{proof}
The reverse implication follows directly from Lemma~\ref{lem:moves-basic}(3): if $A+B\le C$, $\Can(A,x)$, and $\Can(B,y)$, then combining the resulting move sequences produces $R:V\to\N$ with $\Steps(C,R+e_x+e_y)$, so $e_x+e_y\le R+e_x+e_y$ and $\Solves(C,e_x+e_y)$.

The forward implication uses two facts about allocating a pebble. Disjointness refers to individual pebbles. The two boards may have overlapping supports.
\begin{itemize}[itemsep=1.5pt, topsep=2pt]
\item \emph{(Allocation)} Whenever $A+B\le C+e_v$, there exist $J,K:V\to\N$ with $J+K\le C$ such that either ($A\le J+e_v$ and $B\le K$) or ($A\le J$ and $B\le K+e_v$). Indeed, if $A(v)\le C(v)$, then $A\le C$ everywhere (since $A(z)+B(z)\le C(z)$ for $z\ne v$), so $J:=A$ and $K:=C-A$ satisfy $J+K=C$, $A\le J$, and $B\le K+e_v$. Otherwise $A(v)\ge C(v)+1$, which forces $B(v)\le C(v)$ and hence $B\le C$ everywhere. Taking $J:=C-B$ and $K:=B$ gives $J+K=C$, $A\le J+e_v$, and $B\le K$.
\item \emph{(Replacement)} Whenever $\Can(A,x)$, $\Can(P,v)$, and $A\le C+e_v$, we have $\Can(C+P,x)$. This holds by induction on $\Can(A,x)$ with $C$ arbitrary. In the base case $A(z)\ge 1$ ($z=x$), if $z=v$ then $\Can(P,v)$ lifts by monotonicity to $\Can(C+P,v)$, whereas if $z\ne v$ then $1\le A(z)\le C(z)\le (C+P)(z)$ gives $\Can(C+P,z)$. In the join case $A_1+A_2\le A\le C+e_v$ with $\Can(A_1,u)$, $\Can(A_2,u)$, and $ux\in E$, single-pebble allocation gives $J+K\le C$ with $e_v$ assigned to at most one of $A_1,A_2$. Applying the inductive hypothesis to that branch and monotonicity to the other yields $\Can((J+P)+K,x)$ or $\Can(J+(K+P),x)$, hence $\Can(C+P,x)$ since $(J+P)+K=J+(K+P)\le C+P$.
\end{itemize}

Now suppose $\Steps(C,Z)$ with $e_x+e_y\le Z$. We induct on the derivation of $\Steps(C,Z)$. In the zero-step case $C=Z$, taking $A:=e_x$ and $B:=e_y$ satisfies $A+B\le C$, $\Can(e_x,x)$, and $\Can(e_y,y)$. In the step case $C=R+2e_u$ with $uv\in E$ and $\Steps(R+e_v,Z)$, the inductive hypothesis gives $A,B$ with $A+B\le R+e_v$, $\Can(A,x)$, and $\Can(B,y)$. Note that $P:=2e_u$ satisfies $\Can(P,v)$ by the join rule from $uv\in E$ and two copies of $\Can(e_u,u)$. Applying single-pebble allocation to $A+B\le R+e_v$ yields $J+K\le R$ with $e_v$ used by at most one of $A$ or $B$. Replacing $e_v$ by $P=2e_u$ in that branch gives a pair of derivation trees with combined budget $(J+P)+K\le R+2e_u=C$ (or $J+(K+P)\le C$), completing the induction.
\end{proof}

We next prove the combinatorial missed-source lemma governing any pair of opposite-terminal lanes.

\begin{lemma}[A common missed source]\label{lem:miss}
For every pair of labels $\ell,m\in\Labels$ such that $\EndsAt(\ell,0)$ and $\EndsAt(m,1)$, there exists a source $s^*\in\Sources$ such that $\neg\Covers(\ell,s^*)$ and $\neg\Covers(m,s^*)$.
\end{lemma}
\begin{proof}
First observe that every label $\ell$ with $\EndsAt(\ell,a)$ ($a\in\{0,1\}$) is dominated by some choice parameter $p\in\Choice$, in the sense that $\Covers(\ell,s)\implies\Fits(a,p,s)$ for all $s\in\Sources$. If $\ell=(a',p)$ then $\EndsAt(\ell,a)$ forces $a'=a$ and we take $p$ itself. If $\ell=\Priv(t)$ for $t=(b_t,r_t,c_t)\in\Sources$, we take $p:=(b_t,\sigma_0)$ with $\sigma_0\equiv0$, so $\Covers(\ell,s)$ forces $s=t$ and hence $s$'s block equals $b_t$.

Applying this to $\ell$ ($a=0$) and $m$ ($a=1$) produces $p=(f_p,\sigma_p)\in\Choice$ and $q=(f_q,\sigma_q)\in\Choice$. Because there are three blocks $\{0,1,2\}$, there exists a block $k\in\{0,1,2\}\setminus\{f_p,f_q\}$. Set
\[
s^* \;:=\; \bigl(k,\; 1-\sigma_p(k),\; 1-\sigma_q(k)\bigr) \;\in\; \Sources.
\]
Since $k\ne f_p$ and the row of $s^*$ differs from $\sigma_p(k)$, we have $\neg\Fits(0,p,s^*)$ and hence $\neg\Covers(\ell,s^*)$. Symmetrically, since $k\ne f_q$ and the column of $s^*$ differs from $\sigma_q(k)$, we have $\neg\Fits(1,q,s^*)$ and hence $\neg\Covers(m,s^*)$.
\end{proof}

Now fix any source $s^*\in\Sources$ and define the dual weight function $W_{s^*}:V\to\N$ by
\begin{equation}\label{eq:dual-weight}
W_{s^*}(v) \;:=\;
\begin{cases}
1 & \text{if } v = s^*,\\
2 & \text{if } v\in\Sources\setminus\{s^*\},\\
2^{i+1} & \text{if } v=(i,\ell)\in\{0,\dots,14\}\times\Labels \text{ and } \Covers(\ell,s^*),\\
2^{i+2} & \text{if } v=(i,\ell)\in\{0,\dots,14\}\times\Labels \text{ and } \neg\Covers(\ell,s^*),\\
2^{16} = 65{,}536 & \text{if } v\in\{X,Y\}.
\end{cases}
\end{equation}
For any board $C:V\to\N$, write $W_{s^*}\cdot C := \sum_{v\in V}W_{s^*}(v)\,C(v)$ for its weighted charge. Table~\ref{tab:dual-weights} verifies the edge inequality. Figure~\ref{fig:dual-weights} shows why missing a source raises the cost of the last move.

\begin{table}[ht]\setlength{\belowcaptionskip}{5pt}
\centering\footnotesize
\renewcommand{\arraystretch}{1.13}
\caption{The nine adjacency cases for $W(y)\le2W(x)$, with $W=W_{s^*}$. Write $\varphi_\ell=W(0,\ell)$, which is $2$ if $\ell$ covers $s^*$ and $4$ otherwise. In the last two rows $a$ is a terminal served by $\ell$.}\label{tab:dual-weights}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllr@{}}
\toprule
Edge type & Direction $x\to y$ & Weight comparison & $W(y)/W(x)$\\
\midrule
Source clique & $s\to t$ & $W(s),W(t)\in\{1,2\}$ & $\le 2$\\
Terminal clique & $X\to Y$ or $Y\to X$ & $W(X)=W(Y)=2^{16}$ & $=1$\\
Interior clique & $(i,\ell)\to(i,m)$ & $\varphi_m\le4\le 2\varphi_\ell$ & $\le 2$\\
\addlinespace[2pt]
Bottom, up & $t\to(0,\ell)$ & $\varphi_\ell=2$ if $t=s^*$, else $\varphi_\ell\le4$ & $\le 2$\\
Bottom, down & $(0,\ell)\to t$ & $W(t)\le 2\le\varphi_\ell$ & $\le 1$\\
Vertical, up & $(i,\ell)\to(i+1,\ell)$ & $W(y)=2W(x)$ & $=2$\\
Vertical, down & $(i+1,\ell)\to(i,\ell)$ & $W(y)=W(x)/2$ & $=1/2$\\
Top, up & $(14,\ell)\to a$ & $2^{16}\le2\cdot2^{14}\varphi_\ell$ & $\le 2$\\
Top, down & $a\to(14,\ell)$ & $2^{14}\varphi_\ell\le2^{16}$ & $\le 1$\\
\bottomrule
\end{tabular*}
\end{table}

\begin{figure}[ht]
\centering
\resizebox{0.98\linewidth}{!}{%
\begin{tikzpicture}[
   text=TPink,font=\small,
   weight/.style={draw=#1,fill=#1!7,text=#1,rounded corners=3pt,
                  minimum width=1.94cm,minimum height=.80cm,
                  line width=.7pt,inner sep=2pt},
   rail/.style={draw=#1,line width=.9pt},
   head/.style={font=\footnotesize\bfseries},
   desc/.style={font=\footnotesize}]
  \foreach \x/\k in {1.00/0,4.10/1,7.40/{i+1},10.70/15,13.80/16}{
    \node[head] at (\x,2.25) {Layer $\k$};
  }
  \node[weight=TPink] (s) at (1.00,.83) {$1$};
  \node[weight=TPink] (t) at (1.00,-.83) {$2$};
  \node[desc] at (1.00,1.56) {Source $s^*$};
  \node[desc] at (1.00,-1.56) {Other sources};
  \node[weight=TPteal] (c1) at (4.10,.83) {$2$};
  \node[weight=TPteal] (ci) at (7.40,.83) {$2^{i+1}$};
  \node[weight=TPteal] (c15) at (10.70,.83) {$32{,}768$};
  \node[weight=TPred] (m1) at (4.10,-.83) {$4$};
  \node[weight=TPred] (mi) at (7.40,-.83) {$2^{i+2}$};
  \node[weight=TPred] (m15) at (10.70,-.83) {$65{,}536$};
  \node[desc,text=TPteal] at (7.40,1.56) {A label that covers $s^*$};
  \node[desc,text=TPred] at (7.40,-1.56) {A label that misses $s^*$};
  \node[weight=TPink] (end) at (13.80,0) {$65{,}536$};
  \node[desc] at (13.80,.77) {$X$ and $Y$};
  \draw[rail=TPteal] (s) -- (c1);
  \draw[rail=TPink!65] (t.east) -- (c1.west);
  \draw[rail=TPred] (t) -- (m1);
  \draw[rail=TPteal,densely dashed] (c1) -- (ci) -- (c15);
  \draw[rail=TPred,densely dashed] (m1) -- (mi) -- (m15);
  \draw[rail=TPteal] (c15.east) -- (end.west);
  \draw[rail=TPred] (m15.east) -- (end.west);
  \node[desc] at (7.40,0) {Weights double at each vertical step up a lane.};
  \draw[TPink!36,line width=.45pt] (0,-2.02) -- (14.80,-2.02);
  \node[head] at (3.45,-2.53) {Available weight on $C^*$};
  \node[head] at (11.35,-2.53) {Required for both deliveries};
  \node at (3.45,-3.12) {$23\cdot 11{,}200=\mathbf{257{,}600}$};
  \node at (7.40,-3.12) {$\boldsymbol{<}$};
  \node at (11.35,-3.12) {$\mathbf{262{,}144}=4\cdot65{,}536$};
\end{tikzpicture}%
}
\caption{We choose the common missed source $s^*$ using the last move in each of the two derivation trees. Solid lines show possible incidences between groups in adjacent layers. Dashed lines trace a lane through intermediate layers. Each of these two moves starts at a vertex of weight $65{,}536$, even for a move from the opposite terminal.}\label{fig:dual-weights}
\end{figure}

\begin{theorem}[The split target is unreachable]\label{thm:lower}
No pair of boards $A,B:V\to\N$ with $A+B\le C^*$ satisfies both $\Can(A,X)$ and $\Can(B,Y)$. Consequently, $\neg\Solves(C^*,D)$.
\end{theorem}
\begin{proof}
Fix any source $s^*\in\Sources$. We use three properties of the weighted sum.
\begin{enumerate}[label=(\alph*), itemsep=1.5pt, topsep=2pt]
\item For any boards $A,B,C$ with $A+B\le C$, summing $W_{s^*}(v)(A(v)+B(v))\le W_{s^*}(v)C(v)$ over $v\in V$ yields $W_{s^*}\cdot A + W_{s^*}\cdot B \le W_{s^*}\cdot C$.
\item Table~\ref{tab:dual-weights} gives $W_{s^*}(y)\le 2W_{s^*}(x)$ for every directed edge $xy$. In particular, a first site of weight $4$ has only sources of weight $2$ as neighbors in layer~$0$.
\item By structural induction on $\Can(A,v)$, we have $W_{s^*}(v)\le W_{s^*}\cdot A$. If $A(v)\ge 1$ then $W_{s^*}(v)\le W_{s^*}(v)A(v)\le W_{s^*}\cdot A$. If $\Can(A,y)$ arises from $xy\in E$, $A_1+A_2\le A$, $\Can(A_1,x)$, and $\Can(A_2,x)$, then
\[
W_{s^*}(y) \;\le\; 2W_{s^*}(x) \;\le\; W_{s^*}\cdot A_1 + W_{s^*}\cdot A_2 \;\le\; W_{s^*}\cdot A.
\]
\end{enumerate}

Next, consider any board $A:V\to\N$ and terminal $a\in\{0,1\}$ (identifying $0\leftrightarrow X$, $1\leftrightarrow Y$) such that $A(a)=0$ and $\Can(A,a)$. We claim that there exists a label $\ell\in\Labels$ with $\EndsAt(\ell,a)$ such that
\begin{equation}\label{eq:last-move-cost}
\forall s\in\Sources,\qquad \neg\Covers(\ell,s) \;\implies\; 131{,}072 \;\le\; W_s\cdot A.
\end{equation}
Indeed, because $A(a)=0$, $\Can(A,a)$ cannot arise from the base clause, so it must arise from a join along an edge $u\sim a$ with $A_1+A_2\le A$ and $\Can(A_1,u)$, $\Can(A_2,u)$. For every $s\in\Sources$, part~(c) and part~(a) give $2W_s(u)\le W_s\cdot A_1+W_s\cdot A_2\le W_s\cdot A$. By Definition~\ref{def:graph-edges}, the predecessor $u$ of terminal $a$ has one of two forms.
\begin{itemize}[itemsep=1.5pt, topsep=2pt]
\item If $u$ is the opposite terminal $1-a$, then $W_s(u)=65{,}536$ and hence $W_s\cdot A\ge 2\cdot 65{,}536=131{,}072$ for \emph{every} $s\in\Sources$. The private label $\ell:=\Priv(0,0,0)$ satisfies $\EndsAt(\ell,a)$ and~\eqref{eq:last-move-cost}.
\item If $u=(14,\ell)$ with $\EndsAt(\ell,a)$, then for every $s\in\Sources$ with $\neg\Covers(\ell,s)$ we have $W_s(14,\ell)=2^{16}=65{,}536$, yielding $W_s\cdot A\ge 2\cdot 65{,}536=131{,}072$.
\end{itemize}

Now suppose for contradiction that $A+B\le C^*$ with $\Can(A,X)$ and $\Can(B,Y)$. Because $C^*(X)=C^*(Y)=0$, we have $A(X)=0$ and $B(Y)=0$. Applying~\eqref{eq:last-move-cost} to $(A,0)$ and $(B,1)$ yields labels $\ell,m\in\Labels$ with $\EndsAt(\ell,0)$ and $\EndsAt(m,1)$. By Lemma~\ref{lem:miss}, there exists a source $s^*\in\Sources$ covered by neither $\ell$ nor $m$. Therefore,
\[
262{,}144 \;=\; 131{,}072 + 131{,}072 \;\le\; W_{s^*}\cdot A + W_{s^*}\cdot B \;\le\; W_{s^*}\cdot C^*.
\]
On the other hand, $C^*$ places $11{,}200$ pebbles on each of the $12$ sources (one with weight~$1$ and eleven with weight~$2$) and $0$ elsewhere, so
\[
W_{s^*}\cdot C^* \;=\; \bigl(1 + 11\cdot 2\bigr)\cdot 11{,}200 \;=\; 23\cdot 11{,}200 \;=\; 257{,}600 \;<\; 262{,}144,
\]
a contradiction. Finally, if $\Solves(C^*,D)$ held, Theorem~\ref{thm:solves-pair} would produce $A+B\le C^*$ with $\Can(A,X)$ and $\Can(B,Y)$, which is impossible.
\end{proof}

\section{Delivering two pebbles to any one vertex}\label{sec:upper}

We prove the upper bound for every configuration, allowing the two deliveries to depend on the prescribed destination. The first step is to balance the source supply.

\begin{lemma}[Balancing rows and columns]\label{lem:balance}
For each terminal type $a\in\{0,1\}$ and every weight function $f:\Sources\to\N$, there exist choices $p,q\in\Choice$ such that
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item $\Fits(a,p,s)\lor\Fits(a,q,s)$ for every $s\in\Sources$.
\item $2\sum_{s\in\Sources:\,\neg\Fits(a,p,s)} f(s) \;\le\; \sum_{s\in\Sources} f(s)$ and $2\sum_{s\in\Sources:\,\neg\Fits(a,q,s)} f(s) \;\le\; \sum_{s\in\Sources} f(s)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each block $b\in\{0,1,2\}$ and bit $\varepsilon\in\{0,1\}$, define the row total (if $a=0$) or column total (if $a=1$)
\[
\rho_b(\varepsilon) \;:=\;
\begin{cases}
f(b,\varepsilon,0)+f(b,\varepsilon,1) & \text{if } a=0,\\
f(b,0,\varepsilon)+f(b,1,\varepsilon) & \text{if } a=1,
\end{cases}
\]
and the block total $m_b:=\rho_b(0)+\rho_b(1)$, so that $\sum_{s\in\Sources}f(s)=m_0+m_1+m_2$. Choose a permutation $(i,j,k)$ of $\{0,1,2\}$ with $m_j\le m_i$ and $m_k\le m_i$ (so block~$i$ has maximum total mass).

Write $r_\varepsilon:=\rho_j(\varepsilon)$ and $u_\varepsilon:=\rho_k(\varepsilon)$ ($\varepsilon\in\{0,1\}$), so $r_0+r_1=m_j\le m_i$ and $u_0+u_1=m_k\le m_i$. We claim there exists $\alpha\in\{0,1\}$ such that
\begin{equation}\label{eq:balance-pair}
2(r_1+u_\alpha) \;\le\; m_i+m_j+m_k
\qquad\text{and}\qquad
2(r_0+u_{1-\alpha}) \;\le\; m_i+m_j+m_k.
\end{equation}
Indeed, $(r_1+u_\alpha)-(r_0+u_{1-\alpha})=(r_1-r_0)+(u_\alpha-u_{1-\alpha})$. Since $|r_1-r_0|\le m_j\le m_i$ and $|u_1-u_0|\le m_k\le m_i$, choosing $\alpha\in\{0,1\}$ so that $r_1-r_0$ and $u_\alpha-u_{1-\alpha}$ have opposite signs (or either is zero) ensures
\[
\bigl|(r_1+u_\alpha)-(r_0+u_{1-\alpha})\bigr| \;\le\; \max\bigl(|r_1-r_0|,\,|u_1-u_0|\bigr) \;\le\; m_i.
\]
Since $(r_1+u_\alpha)+(r_0+u_{1-\alpha})=m_j+m_k$, adding and subtracting the absolute-difference bound yields both inequalities of~\eqref{eq:balance-pair}.

Now define $\sigma:\{0,1,2\}\to\{0,1\}$ by $\sigma(j):=0$ and $\sigma(t):=1-\alpha$ for $t\ne j$, and set $p:=(i,\sigma)$ and $q:=(i,1-\sigma)$. For every source $s=(b,r,c)\in\Sources$, its relevant coordinate equals either $\sigma(b)$ or $1-\sigma(b)$, establishing~(1). Because block~$i$ is free for both $p$ and $q$, the sources missed by $p$ are precisely row/column $1-\sigma(j)=1$ in block~$j$ and row/column $1-\sigma(k)=\alpha$ in block~$k$, with combined weight $r_1+u_\alpha$. Similarly, the sources missed by $q$ have combined weight $r_0+u_{1-\alpha}$. Hence~\eqref{eq:balance-pair} directly gives~(2).
\end{proof}

\begin{lemma}[Constrained integer board splitting]\label{lem:split-board}
Let $C:V\to\N$ be a board on $G$.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item \emph{(Subboard extraction and additivity)} For any boards $A,B$, $|A+B|=|A|+|B|$. For every integer $0\le n\le |C|$, there exists a board $A\le C$ with $|A|=n$.
\item \emph{(Constrained split)} Suppose predicates $P,Q:V\to\{\mathrm{false},\mathrm{true}\}$ satisfy $P(v)\lor Q(v)$ for every $v\in V$, $|C|\ge 134{,}400$, and
\[
2\sum_{v\in V:\,\neg P(v)} C(v) \;\le\; |C|,
\qquad
2\sum_{v\in V:\,\neg Q(v)} C(v) \;\le\; |C|.
\]
Then there exist boards $A,B$ with $A+B\le C$, $|A|\ge 67{,}200$, $|B|\ge 67{,}200$, $\supp(A)\subseteq\{v:P(v)\}$, and $\supp(B)\subseteq\{v:Q(v)\}$.
\item \emph{(Terminal-eligible split)} For each terminal type $a\in\{0,1\}$ and every board $C$ with $|C|\ge 134{,}400$, there exist choices $p,q\in\Choice$ and boards $A,B$ with $A+B\le C$, $|A|\ge 67{,}200$, $|B|\ge 67{,}200$, and
\[
\forall s\in\Sources,\quad \bigl(\neg\Fits(a,p,s)\Rightarrow A(s)=0\bigr)\;\land\;\bigl(\neg\Fits(a,q,s)\Rightarrow B(s)=0\bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Additivity $|A+B|=|A|+|B|$ is immediate from linearity of finite sums. For subboard extraction, we prove by induction on $|U|$ that for every subset $U\subseteq V$ and every integer $0\le n\le\sum_{v\in U}C(v)$ there exists $A\le C$ with $\sum_{v\in U}A(v)=n$. The empty set forces $n=0$. When adjoining $v\notin U$, set $A(v):=\min(n,C(v))$ and apply the inductive hypothesis on $U$ to the remaining demand $\max(0,n-C(v))$. Taking $U=V$ gives~(1).

(2) Partition $C=L+R+E$ pointwise by assigning each vertex $v\in V$ to the forced-$P$ board $L$ if $\neg Q(v)$ (hence $P(v)$), to the forced-$Q$ board $R$ if $\neg P(v)$ (hence $Q(v)$), and to the flexible board $E$ if $P(v)\land Q(v)$. By hypothesis, $2|R|\le|C|$ and $2|L|\le|C|$. Hence
\[
|E| \;=\; |C| - |L| - |R| \;\ge\; |C| - |L| - \floor{|C|/2} \;\ge\; 67{,}200 - |L|
\]
whenever $|L|\le 67{,}200$. Setting $n:=\max(0,67{,}200-|L|)\le |E|$, part~(1) extracts $J\le E$ with $|J|=n$. Set $K:=E-J$, $A:=L+J$, and $B:=R+K$. Then $A+B=L+R+E=C$. If $|L|\le 67{,}200$, then $|A|=|L|+(67{,}200-|L|)=67{,}200$ and $|B|=|C|-67{,}200\ge 67{,}200$. If $|L|>67{,}200$, then $J=0$, $|A|=|L|>67{,}200$, and $|B|=|R|+|E|=|C|-|L|\ge |L|>67{,}200$ (since $2|L|\le|C|$). Finally, every vertex with $A(v)>0$ lies in $\supp(L)\cup\supp(E)\subseteq\{v:P(v)\}$, and every vertex with $B(v)>0$ lies in $\supp(R)\cup\supp(E)\subseteq\{v:Q(v)\}$.

(3) Apply Lemma~\ref{lem:balance} to $f(s):=C(s)$ ($s\in\Sources$) to obtain $p,q\in\Choice$. Define $P(v)$ to be $\Fits(a,p,v)$ for $v\in\Sources$ and $\mathrm{true}$ for $v\notin\Sources$, and similarly $Q(v)$ for $q$. Then $P(v)\lor Q(v)$ holds for all $v\in V$, and the excluded sums vanish outside $\Sources$, so $2\sum_{\neg P}C\le\sum_{s\in\Sources}C(s)\le |C|$ and likewise for $Q$. Applying~(2) yields~(3).
\end{proof}

\needspace{9\baselineskip}
We next introduce $k$-packets and establish the general inductive path-delivery lemma. For an integer $k\ge 0$ and a packet-count board $F:V\to\N$, write $kF$ for the physical board $(kF)(v):=k\cdot F(v)$. Define the one-step relation $\Hop(x,y):\iff (x=y\lor xy\in E)$.

\begin{lemma}[Packet budgets and path delivery]\label{lem:packet-road}
For boards on $G$, the following statements hold.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item \emph{(Packet algebra and splitting)} For $k\in\N$, $A\le B\implies kA\le kB$ and $kA+kB=k(A+B)$. For $n\in\N$ with $2n\le|C|$, there exist $A,B$ with $A+B=C$, $|A|\ge n$, and $|B|\ge n$.
\item \emph{(Packet budgets)} For $k\in\{2,4\}$ and any board $C$, $|C|\le k|\floor{C/k}|+(k-1)\cdot 914$. Consequently, every board with $|C|\ge 67{,}200$ admits a pair-packet board $F$ with $2F\le C$ and $|F|\ge 2^{15}=32{,}768$, and every board with $|C|\ge 134{,}400$ admits a quadruple-packet board $F$ with $4F\le C$ and $|F|\ge 2\cdot 2^{14}=32{,}768$.
\item \emph{(Short-hop delivery)} $\Hop(x,x)$ holds for all $x\in V$. If $\Hop(x,y)$ and $\Can(A,x)$, then $\Can(A+A,y)$. In particular, $\Hop(x,y)\implies\Can(2e_x,y)$, and $\Hop(x,y)\land\Hop(y,z)\implies\Can(4e_x,z)$.
\item \emph{(Path Delivery Lemma)} Let $d,k\in\N$, let $v_0,v_1,\dots,v_d\in V$ satisfy $v_{i+1}\sim v_i$ for every $0\le i<d$, and let $F:V\to\N$ satisfy $|F|\ge 2^d$. If every $u\in\supp(F)$ admits an index $j\in\{0,\dots,d\}$ such that $\Can(ke_u,v_j)$, then $\Can(kF,v_0)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Monotonicity and distributivity of scalar multiplication by $k$ follow pointwise. If $2n\le|C|$, Lemma~\ref{lem:split-board}(1) extracts $A\le C$ with $|A|=n$, and $B:=C-A$ satisfies $A+B=C$ and $|B|=|C|-n\ge n$.

(2) Pointwise, every integer satisfies $C(v)\le k\floor{C(v)/k}+(k-1)$. Summing over all $|V|=914$ vertices (Proposition~\ref{prop:graph-basic}(1)) gives $|C|\le k|\floor{C/k}|+(k-1)\cdot 914$. Take $F(v):=\floor{C(v)/k}$, so $kF\le C$. If $k=2$ and $|C|\ge 67{,}200$, then $2|F|\ge 67{,}200-914=66{,}286$, giving $|F|\ge 33{,}143>32{,}768=2^{15}$. If $k=4$ and $|C|\ge 134{,}400$, then $4|F|\ge 134{,}400-2{,}742=131{,}658$, giving $|F|\ge 32{,}915>32{,}768=2\cdot 2^{14}$.

(3) Reflexivity is immediate. If $\Hop(x,y)$ and $\Can(A,x)$, then either $x=y$ (giving $\Can(A+A,y)$ by Lemma~\ref{lem:moves-basic}(1)) or $xy\in E$ (giving $\Can(A+A,y)$ by the join rule). Applying this once to $\Can(e_x,x)$ yields $\Can(2e_x,y)$, and applying it a second time along $\Hop(y,z)$ yields $\Can(4e_x,z)$ since $2e_x+2e_x=4e_x$.

(4) We induct on $d$. For $d=0$, $|F|\ge 1$ guarantees some $u\in\supp(F)$. By hypothesis $\Can(ke_u,v_0)$, and since $ke_u\le kF$, Lemma~\ref{lem:moves-basic}(1) gives $\Can(kF,v_0)$.

For $d+1$, if some $u\in\supp(F)$ already satisfies $\Can(ke_u,v_0)$, then monotonicity again gives $\Can(kF,v_0)$. Otherwise, every $u\in\supp(F)$ satisfies $\Can(ke_u,v_j)$ for some $1\le j\le d+1$. Since $|F|\ge 2^{d+1}=2\cdot 2^d$, part~(1) splits $F=A+B$ with $|A|\ge 2^d$ and $|B|\ge 2^d$. Applying the inductive hypothesis to the shortened path $v_1,\dots,v_{d+1}$ for both $A$ and $B$ yields $\Can(kA,v_1)$ and $\Can(kB,v_1)$. Since $v_1\sim v_0$ and $kA+kB=kF$, the join rule yields $\Can(kF,v_0)$.
\end{proof}

\begin{proposition}[Delivery to sources, terminals, and interior vertices]\label{prop:cases-upper}
Let $C:V\to\N$ be a board on $G$.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item \emph{(Sources)} For every $s\in\Sources$, if $|C|\ge 67{,}200$ then $\Can(C,s)$. Consequently, if $|C|\ge 134{,}400$ then $\Solves(C,2e_s)$.
\item \emph{(Terminals)} For each terminal $a\in\{0,1\}$ ($0\leftrightarrow X$, $1\leftrightarrow Y$) and choice $p\in\Choice$, if $|C|\ge 67{,}200$ and $C(s)=0$ for every $s\in\Sources$ with $\neg\Fits(a,p,s)$, then $\Can(C,a)$. Consequently, if $|C|\ge 134{,}400$ then $\Solves(C,2e_a)$.
\item \emph{(Interior vertices)} For every interior vertex $(j,\ell)\in\{0,\dots,14\}\times\Labels$ and every quadruple-packet board $F:V\to\N$ with $|F|\ge 2^{14}=16{,}384$, we have $\Can(4F,(j,\ell))$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Fix $s\in\Sources$ and consider the length-$15$ path $v_0:=s$, $v_{i+1}:=(i,\Priv(s))$ ($0\le i\le 14$) along the private column of $s$. Every vertex $u\in V$ satisfies $\Hop(u,v_j)$ for some $0\le j\le 15$. Any source $t\in\Sources$ hops to $v_0=s$ in the layer-$0$ clique, any interior vertex $(i,m)$ hops to $v_{i+1}=(i,\Priv(s))$ in the layer-$(i+1)$ clique, and both terminals $X,Y$ are adjacent to $v_{15}=(14,\Priv(s))$. If $|C|\ge 67{,}200$, Lemma~\ref{lem:packet-road}(2) gives $2F\le C$ with $|F|\ge 2^{15}$, Lemma~\ref{lem:packet-road}(3) gives $\Can(2e_u,v_j)$ for each $u$ and some $j=j(u)$, and Lemma~\ref{lem:packet-road}(4) yields $\Can(2F,s)$ and hence $\Can(C,s)$. If $|C|\ge 134{,}400$, Lemma~\ref{lem:packet-road}(1) splits $C=A+B$ with $|A|,|B|\ge 67{,}200$, giving $\Can(A,s)$ and $\Can(B,s)$, whence $\Solves(C,2e_s)$ by Theorem~\ref{thm:solves-pair}.

(2) Fix $a\in\{0,1\}$ and $p\in\Choice$, and consider the length-$15$ path $v_0:=a$, $v_{t+1}:=(14-t,(a,p))$ ($0\le t\le 14$) descending from terminal $a$ along column $(a,p)$. Every vertex $u\in V$ that is either non-source or a source satisfying $\Fits(a,p,u)$ obeys $\Hop(u,v_j)$ for some $0\le j\le 15$. An eligible source $s$ is adjacent to $v_{15}=(0,(a,p))$, an interior vertex $(i,m)$ hops to $v_{15-i}=(i,(a,p))$ in its layer clique, and both terminals hop to $v_0=a$ in the layer-$16$ clique. If $|C|\ge 67{,}200$ and $C(s)=0$ whenever $\neg\Fits(a,p,s)$, Lemma~\ref{lem:packet-road}(2) gives $2F\le C$ with $|F|\ge 2^{15}$. Every $u\in\supp(F)$ has $C(u)\ge 2>0$ and is therefore eligible, so Lemma~\ref{lem:packet-road}(3)--(4) yields $\Can(C,a)$. For any board with $|C|\ge 134{,}400$, Lemma~\ref{lem:split-board}(3) produces $p,q\in\Choice$ and $A+B\le C$ with $|A|,|B|\ge 67{,}200$ meeting the eligibility condition for $p$ and $q$, respectively. Thus $\Can(A,a)$ and $\Can(B,a)$, giving $\Solves(C,2e_a)$ by Theorem~\ref{thm:solves-pair}.

(3) Fix an interior vertex $(j,\ell)\in\{0,\dots,14\}\times\Labels$ and define the height map $\Height:V\to\{0,\dots,14\}$ by $\Height(s):=0$ for $s\in\Sources$, $\Height(i,m):=i$ for $(i,m)\in\{0,\dots,14\}\times\Labels$, and $\Height(X)=\Height(Y):=14$. Every vertex $u\in V$ can land on column $\ell$ at height $\Height(u)$ in at most two hops, yielding $\Can(4e_u,(\Height(u),\ell))$ by Lemma~\ref{lem:packet-road}(3).
\begin{itemize}[itemsep=1pt, topsep=2pt]
\item A source $s\in\Sources$ steps to $(0,\Priv(s))$ and hops across layer~$1$ to $(0,\ell)$.
\item An interior vertex $(i,m)$ hops directly across layer~$i+1$ to $(i,\ell)$.
\item A terminal $a\in\{X,Y\}$ steps to $(14,\Priv(0,0,0))$ and hops across layer~$15$ to $(14,\ell)$.
\end{itemize}
Given $F:V\to\N$ with $|F|\ge 2^{14}$, restrict $F$ to the two possibly overlapping height ranges
\[
A(u) \;:=\; \begin{cases} F(u) & \text{if } \Height(u)\le j,\\ 0 & \text{otherwise,}\end{cases}
\qquad
B(u) \;:=\; \begin{cases} F(u) & \text{if } \Height(u)\ge j,\\ 0 & \text{otherwise.}\end{cases}
\]
Only one restriction will be used for this delivery, so no packet is spent twice. Pointwise $F\le A+B$, so $|F|\le|A|+|B|$. Moreover, since $(2^j-1)(2^{14-j}-1)\ge 0$ for every $j\in\{0,\dots,14\}$, we have
\begin{equation}\label{eq:arm-ineq}
2^j + 2^{14-j} \;\le\; 2^{14} + 1.
\end{equation}
If $|A|\ge 2^j$, then applying Lemma~\ref{lem:packet-road}(4) along the path $(j,\ell),(j-1,\ell),\dots,(0,\ell)$ of length~$j$ yields $\Can(4A,(j,\ell))$ and hence $\Can(4F,(j,\ell))$ by monotonicity. Otherwise $|A|\le 2^j-1$, and~\eqref{eq:arm-ineq} gives
\[
|B| \;\ge\; |F| - |A| \;\ge\; 2^{14} - (2^j-1) \;\ge\; 2^{14-j}.
\]
Applying Lemma~\ref{lem:packet-road}(4) along the path $(j,\ell),(j+1,\ell),\dots,(14,\ell)$ of length~$14-j$ yields $\Can(4B,(j,\ell))$ and hence $\Can(4F,(j,\ell))$.
\end{proof}

\begin{theorem}[Two pebbles at any prescribed vertex]\label{thm:upper}
For every board $C:V\to\N$ with $|C|\ge 134{,}400$ and every single vertex $r\in V$, we have $\Solves(C,2e_r)$.
\end{theorem}
\begin{proof}
We partition $V$ into its three summands. If $r\in\Sources$ or $r\in\{X,Y\}$, Proposition~\ref{prop:cases-upper}(1)--(2) immediately yields $\Solves(C,2e_r)$. If $r=(j,\ell)\in\{0,\dots,14\}\times\Labels$, Lemma~\ref{lem:packet-road}(2) produces $F:V\to\N$ with $4F\le C$ and $|F|\ge 2\cdot 2^{14}$, and Lemma~\ref{lem:packet-road}(1) splits $F=A+B$ with $|A|\ge 2^{14}$ and $|B|\ge 2^{14}$. Proposition~\ref{prop:cases-upper}(3) then gives $\Can(4A,(j,\ell))$ and $\Can(4B,(j,\ell))$ with $4A+4B=4F\le C$, so Theorem~\ref{thm:solves-pair} yields $\Solves(C,2e_r)$.
\end{proof}

\needspace{9\baselineskip}
\section{Thresholds and proof of Theorem~\ref{thm:main}}\label{sec:main-proof}

For the graph $G$, we now show that the two maxima in~\eqref{eq:pebbling-numbers} agree with the least uniform thresholds used in the proof.

For any demand $D:V\to\N$ and integer $m\in\N$, say that $m$ is a \emph{valid threshold} for $D$ if every board $C$ with $|C|\ge m$ satisfies $\Solves(C,D)$ (equivalent to $|C|=m\implies\Solves(C,D)$ by Lemma~\ref{lem:moves-basic}(4)). Define
\[
\begin{aligned}
\peb(G,D)&:=\inf\{m\in\N : m \text{ is valid for } D\},\\
\peb_t(G)&:=\inf\{m\in\N : m \text{ is valid for } te_r \text{ for every } r\in V\},\\
\peb(G,t)&:=\inf\{m\in\N : m \text{ is valid for every } D \text{ with } |D|=t\}.
\end{aligned}
\]

\needspace{6\baselineskip}
\begin{lemma}[Thresholds and maxima]\label{lem:thresholds}
The following claims hold on the $914$-vertex graph $G$.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item \emph{(Finite upper bound)} For every demand $D:V\to\N$, the integer $134{,}400\,|D|$ is a valid threshold for $D$.
\item \emph{(Minimality and specification)} Each of $\peb(G,D)$, $\peb_t(G)$ and $\peb(G,t)$ belongs to its defining set and is at most every other member of that set.
\item \emph{(Attainment)} For each $t\in\N$, the two uniform thresholds agree with the maxima in~\eqref{eq:pebbling-numbers}, and both maxima are attained.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) We induct on $|D|$. If $|D|=0$, then $D=0\le C$ for every board $C$, so $0$ is valid via zero moves. Otherwise some $v\in V$ has $D(v)\ge 1$. Write $D=E+e_v$ with $|E|=|D|-1$. Given any board $C$ with $|C|\ge 134{,}400\,|D|$, Lemma~\ref{lem:split-board}(1) extracts $A\le C$ with $|A|=134{,}400$, leaving $B:=C-A$ with $|B|\ge 134{,}400\,|E|$. By Theorem~\ref{thm:upper}, $\Solves(A,2e_v)$ and hence $\Solves(A,e_v)$, while the inductive hypothesis gives $\Solves(B,E)$. Framing the two move sequences sequentially (via Lemma~\ref{lem:moves-basic}(2)) yields $\Solves(A+B,E+e_v)$, i.e., $\Solves(C,D)$.

(2) Part~(1) shows that each defining subset of $\N$ is nonempty (containing $134{,}400\,|D|$ or $134{,}400\,t$), so by the well-ordering principle of $\N$ each infimum belongs to its defining set and is bounded above by every member of that set.

(3) For either set of demands (all stacks or all demands of mass $t$), let $M$ be the uniform threshold. Each individual threshold is at most $M$. If all were strictly smaller, then $M>0$ since both sets contain a stack. Every individual threshold would be at most $M-1$. Validity persists at larger sizes, so $M-1$ would be a uniform threshold as well, contradicting minimality.
\end{proof}

\begin{theorem}[Failure of all four formulations]\label{thm:refutation}
The graph $G$ and split target $D=e_X+e_Y$ satisfy the following statements.
\begin{enumerate}[label=(\arabic*), itemsep=1.5pt, topsep=2pt]
\item $\peb_2(G)\le 134{,}400$ and $134{,}400 < \peb(G,D)$, hence $\peb_2(G)<\peb(G,D)$.
\item $\peb_2(G) < \peb(G,2)$.
\item $\peb(G,2e_r) < \peb(G,D)$ for every $r\in V$.
\item Both the Weak Target Conjecture~\eqref{eq:weak-target} and the Strong Target Conjecture~\eqref{eq:strong-target} are false on $G$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Theorem~\ref{thm:upper} makes $134{,}400$ a valid threshold for every stack of size two. No threshold at most $134{,}400$ is valid for $D$, since $C^*$ has that size and fails by Theorem~\ref{thm:lower}. Lemma~\ref{lem:thresholds} now gives the strict separation.

(2) Since $|D|=2$, we have $\peb(G,D)\le\peb(G,2)$ by Lemma~\ref{lem:thresholds}(3). Apply (1).

(3) The rooted thresholds are all at most $\peb_2(G)$, so (1) gives the result.

(4) The weak inequality contradicts (1) directly. Since $|\supp(D)|=2$, the strong inequality would even require $\peb(G,D)+1\le\peb_2(G)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:graph-basic} and~\ref{prop:geometry} give the graph parameters. Theorems~\ref{thm:lower} and~\ref{thm:upper} establish the two delivery claims. The threshold inequalities follow from Lemma~\ref{lem:thresholds}(3) and Theorem~\ref{thm:refutation}.
\end{proof}

\section{Infinite families and sharper bounds}\label{sec:audit}
\subsection{Varying the number of layers}\label{subsec:twelve}

Let $d\ge 1$. Replace the $15$ interior layers by $d$ layers with indices $0,\ldots,d-1$, keeping the incidence rules at the two ends. Write $G_d$ for this graph. In $G_d^{\rm red}$ restrict the choices $(f,\sigma)$ to those with $\sigma(f)=0$. This leaves $3\cdot2^2=12$ labels of each directional type and all twelve private labels. Each omitted choice has a retained representative with exactly the same coverage and terminal. We prove the bounds directly for both graphs.

\begin{theorem}[Uniform bounds]\label{thm:family}
Let $H_d$ denote either $G_d$ or $G_d^{\rm red}$, and put $D_d=e_X+e_Y$. Both graphs are connected and simple, of diameter $d+1$. Their orders $N$ are $60d+14$ and $36d+14$, respectively. For every $d\ge14$,
\begin{equation}\label{eq:family}
 \peb_2(H_d)\le U_d:=2^{d+2}+3N-3
 < L_d:=12\floor{\frac{2^{d+3}-1}{23}}+1
 \le\peb(H_d,D_d).
\end{equation}
For $d\ge14$, each graph violates all four formulations in Table~\ref{tab:conjectures}.
\end{theorem}
\begin{proof}
The order follows by counting the labels. The private columns and the cliques still give connectivity. The paths used in Proposition~\ref{prop:geometry} give an upper bound $d+1$ on every distance, with equality between each source and either terminal.

\emph{Upper bound.} Set $h=2^{d+1}+N-1$. A board with fewer than $2^d$ disjoint pairs at its vertices has size at most $2(2^d-1)+N=h-1$. Likewise, a board with fewer than $2\cdot2^{d-1}$ disjoint quadruples has size at most $4(2^d-1)+3N=U_d-1$. These bounds count at most one or three unused pebbles at each vertex, respectively.

Since $U_d\ge2h$, the splitting argument in Lemma~\ref{lem:split-board} applies with $h$ in place of $67{,}200$ and $2h$ in place of $134{,}400$. For a terminal we use Lemma~\ref{lem:balance} and set each free bit to zero in the reduced graph, preserving eligibility. For a source, any split into two parts of mass at least $h$ suffices. Each part supplies $2^d$ pairs, which yield one delivery along a path of length $d$ as in Proposition~\ref{prop:cases-upper}. For an interior destination, split the quadruples into two disjoint groups of at least $2^{d-1}$ each. All vertices are within two hops of the chosen column. The argument for the two height ranges applies to each group because
\[
  2^j+2^{d-1-j}\le 2^{d-1}+1\qquad (0\le j\le d-1).
\]
The two deliveries on disjoint supplies give the upper bound.

\emph{Lower bound.} For a board supported on the sources, write $u_s$ for its piles and $M=\sum_s u_s$. Keep the weights in~\eqref{eq:dual-weight} with terminal weight $2^{d+1}$ and last interior index $d-1$. The edge inequalities in Table~\ref{tab:dual-weights} still hold. The proof of Theorem~\ref{thm:lower} furnishes a common missed source $s$ for any successful pair of deliveries. Each last predecessor then has weight $2^{d+1}$, including a predecessor at the other terminal. Thus success requires
\begin{equation}\label{eq:necessary}
   2M-u_s\ge 4\cdot 2^{d+1}=2^{d+3}\quad\text{for some }s\in\Sources.
\end{equation}
For $u_s=\floor{(2^{d+3}-1)/23}$ at every source, the left side equals $23u_s<2^{d+3}$ for every $s$. This is an unsuccessful board of size $L_d-1$.

\emph{Strict comparison.} Write $n=d-1$. In both families,
\[
 U_d\le8\cdot2^n+180n+219,\qquad
 23L_d\ge192\cdot2^n-253.
\]
The second inequality follows by bounding the remainder after division by $23$ by $22$. Hence
\begin{equation}\label{eq:gap}
 23(L_d-U_d)\ge 8\cdot2^n-4140n-5290.
\end{equation}
At $n=13$ the right side is positive. Its successive increments $8\cdot2^n-4140$ are positive thereafter. The threshold argument of Section~\ref{sec:main-proof} applies with $U_d$ in place of $134{,}400$, so the strict comparison has the four consequences claimed.
\end{proof}

\begin{corollary}[Two witnesses of diameter $15$]\label{cor:small}
At $d=14$ the full and reduced graphs have $854$ and $518$ vertices, respectively, and satisfy
\[
\begin{aligned}
 \peb_2(G_{14}) &\le68{,}095<68{,}377\le\peb(G_{14},D_{14}),\\
 \peb_2(G_{14}^{\rm red}) &\le67{,}087<68{,}377\le\peb(G_{14}^{\rm red},D_{14}).
\end{aligned}
\]
\end{corollary}
\begin{proof}
Use $d=14$ in~\eqref{eq:family}. The uniform losing pile has size $5{,}698$.
\end{proof}

\begin{corollary}[A sharper separation on $G=G_{15}$]\label{cor:sharp}
For the graph of Theorem~\ref{thm:main},
\[
  \peb_2(G)\le133{,}811<136{,}771\le\peb(G,D)\le\peb(G,2).
\]
\end{corollary}
\begin{proof}
The upper bound is $U_{15}$ for $N=914$. Place $11{,}398$ pebbles on each source in row~$0$ and $11{,}397$ on each in row~$1$. The total is $M=136{,}770$. For every source, $2M-u_s\le262{,}143<2^{18}$. By~\eqref{eq:necessary} the board fails. The last inequality follows from $|D|=2$.
\end{proof}

\begin{theorem}[Additive and multiplicative separation]\label{thm:growth}
For either family in Theorem~\ref{thm:family},
\[
 \peb(H_d,D_d)-\peb_2(H_d)\ge2^{d-3}\quad(d\ge16),\qquad
 \liminf_{d\to\infty}\frac{\peb(H_d,D_d)}{\peb_2(H_d)}\ge\frac{24}{23}.
\]
\end{theorem}
\begin{proof}
With $n=d-1$, the inequality $9\cdot2^n\ge16{,}560n+21{,}160$ holds at $n=15$ and persists by doubling. Substitution in~\eqref{eq:gap} gives $L_d-U_d\ge2^{n-2}$.

The denominator is positive. Indeed, the split threshold is at least $L_d\ge1$ and at most $2\peb_2(H_d)$ by using two disjoint boards of mass $\peb_2(H_d)$, one per terminal. Thus the ratios lie in $[0,2]$. For integers $a\ge0$, $b>0$ with $23a<24b$, our bounds give
\[
 23(bL_d-aU_d)\ge 8(24b-23a)2^n-4140an-5037a-253b.
\]
The coefficient of $2^n$ is positive, so eventually $aU_d<bL_d$. For example, $2^n\ge n^2$ for $n\ge4$ by induction, and $n\ge5037a+253b+4$ suffices. The ratio eventually exceeds every such rational, which proves the stated real lower limit.
\end{proof}

\subsection{A smaller construction on nine sources}\label{subsec:grid}

A single $3\times3$ array gives a smaller example and raises the asymptotic ratio bound from $24/23$ to $18/17$. At its first site each lane serving $X$ omits a source row, and each lane serving $Y$ omits a column. Their intersection determines the weights. We now form packets \emph{before} assigning them to lanes.

For $d\ge1$, the graph $J_d$ has nine sources $(r,c)\in\{0,1,2\}^2$ in layer $0$ and terminals $X,Y$ in layer $d+1$. Each layer from $1$ to $d$ has nine sites labeled $X_i,Y_i,P_i$ for $i\in\{0,1,2\}$. Every layer is a clique. Consecutive interior layers match equal labels. The end incidences are given below.
\[
\begin{array}{c|c|c}
\text{Label}&\text{Sources adjacent to its first site}&
\text{Terminals adjacent to its last site}\\ \hline
 X_i&r\ne i&X\\
 Y_i&c\ne i&Y\\
 P_i&r\ne i\ \text{and}\ c\ne i& X,Y
\end{array}
\]
There are no other edges. Figure~\ref{fig:grid} illustrates the choice of a missed source. Put $E_d=e_X+e_Y$ on $J_d$ and write
\[
 A_d=2^{d+2}+9d+30,\qquad
 u_d=\floor{\frac{2^{d+3}-1}{17}},\qquad B_d=9u_d+1.
\]

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\lab in {0/{X_0},3.52/{Y_2},7.04/{X_0\ \mathrm{and}\ Y_2}}{
  \begin{scope}[shift={(\offset,0)}]
  \node at (0,1.08) {$\lab$};
  \foreach \r in {0,1,2}{
    \node[font=\scriptsize,text=TPink] at (-1.0,0.50-0.50*\r) {$\r$};
    \node[font=\scriptsize,text=TPink] at (-0.50+0.50*\r,-0.99) {$\r$};
    \foreach \c in {0,1,2}{
      \pgfmathtruncatemacro{\rowhit}{(\r>0)&&(\offset<1||\offset>6)}
      \pgfmathtruncatemacro{\colhit}{(\c<2)&&(\offset>1)}
      \begin{scope}[shift={(-0.50+0.50*\c,0.50-0.50*\r)}]
        \ifnum\rowhit=1
          \fill[TPteal!11] (-.25,-.25) rectangle (.25,.25);
          \fill[TPteal] (0,0) circle (.075);
        \fi
        \ifnum\colhit=1
          \ifnum\rowhit=0 \fill[TPochre!10] (-.25,-.25) rectangle (.25,.25);\fi
          \draw[TPochre,line width=.9pt] (0,0) circle (.135);
        \fi
      \end{scope}
    }
  }
  \ifdim\offset pt>6pt
    \fill[TPred!12] (.25,.25) rectangle (.75,.75);
    \node[text=TPred] at (.5,.5) {$s$};
  \fi
  \draw[TPink!75,step=.5cm,shift={(-.75,-.75)}] (0,0) grid (1.5,1.5);
  \end{scope}
}
\end{tikzpicture}
\caption{Coverage on the nine sources. Dots mark the cells covered by $X_0$ and rings those covered by $Y_2$. The only cell missed by both is $s=(0,2)$. Replacing either label by the corresponding $P_i$ preserves this omission.}\label{fig:grid}
\end{figure}

\begin{theorem}[Nine-source construction]\label{thm:grid}
The graph $J_d$ is connected and simple, with $9d+11$ vertices, $45d+88$ edges and diameter $d+1$. For every $d\ge9$,
\begin{equation}\label{eq:grid}
 \peb_2(J_d)\le A_d<B_d\le\peb(J_d,E_d)\le\peb(J_d,2).
\end{equation}
Thus all four formulations in Table~\ref{tab:conjectures} fail on $J_d$ for $d\ge9$.
\end{theorem}

\begin{proof}
The disjoint-derivation argument of Theorem~\ref{thm:solves-pair} uses only the move rule. The path argument of Lemma~\ref{lem:packet-road}(4) applies to any path. We use both for $J_d$.

The cliques contribute $36(d+1)+1$ edges, the matchings $9(d-1)$, and the two ends $48$ and $12$, respectively. For any source $(r,c)$ choose $i\notin\{r,c\}$. Lane $P_i$ gives a path of length $d+1$ to either terminal, and no path can cross the layers faster. From a source or a terminal, any site of the nearest interior layer is at most two steps away. Following a lane then takes at most $d-1$ more steps. Two interior sites are at distance at most $d$ using at most one lateral edge. This proves the diameter claim.

\emph{Stacked targets.}
Take any board of size $A_d$. Pair the pebbles at each vertex. Since at most $9d+11$ pebbles are left unpaired, we can select $2^{d+1}$ pairs. Any $2^d$ pairs on or adjacent to a path of length $d$ suffice for one delivery to an endpoint by Lemma~\ref{lem:packet-road}. For a source $(r,c)$, take the path from that source through lane $P_i$ as above, ending at its last site. Every vertex is on or adjacent to this path. Split the pairs equally to obtain two deliveries.

For $X$, count the selected pairs on each row of sources. Choose two distinct rows $i,j$ each containing at most $2^d$ pairs. Such rows exist since at most one row contains more than half of the selected pairs. Give the pairs in row $i$ to lane $X_j$ and those in row $j$ to lane $X_i$. All remaining pairs are eligible for either path from $X$ to the first site of the lane. Fill both groups to $2^d$ pairs and deliver once along each path. The same argument with columns works for $Y$.

For an interior destination, start again with the original board and fix the destination's lane. Form as many pairs as possible at each interior site and as many quadruples as possible at each of the eleven end vertices. Each packet puts a pebble on the lane, since the distances are at most one and two, respectively. The $p$ packets contain at most $4p$ pebbles. At most one pebble remains at each interior site and at most three at each end vertex. Hence
\[
 A_d\le4p+9d+3\cdot 11,\qquad 4p\ge2^{d+2}-3.
\]
Since $4p$ is divisible by four, $p\ge2^d$. Use two groups of $2^{d-1}$ pebbles on the lane. For a destination at distance $j$ from the first site, one side of each group suffices, since $2^j+2^{d-1-j}\le 2^{d-1}+1$. Indeed, if this group has no pebble at the destination and neither side suffices, the group has at most $(2^j-1)+(2^{d-1-j}-1)<2^{d-1}$ pebbles. This gives two deliveries with disjoint supplies.

\emph{Split target.}
Suppose the board with $u_d$ pebbles per source and none elsewhere solves $E_d$. By Theorem~\ref{thm:solves-pair}, take disjoint derivations at $X$ and $Y$. If the last move to $X$ uses lane $X_i$ or $P_i$, the first site misses row $i$. Likewise a lane $Y_j$ or $P_j$ for $Y$ misses column $j$. For a move from the opposite terminal, choose that index arbitrarily. As in Theorem~\ref{thm:lower}, give $s=(i,j)$ weight one and the other sources weight two. In physical layer $h\in\{1,\ldots,d\}$ a site has weight $2^h$ if its label covers $s$ and $2^{h+1}$ otherwise. Each terminal has weight~$2^{d+1}$.

Adjacent weights differ by a factor of at most two. In particular, no first site of weight four is adjacent to $s$. Both final predecessors have weight $2^{d+1}$. The derivations use disjoint initial supplies, so their combined weight must be at least $4\cdot2^{d+1}$. The initial weight is only $17u_d<2^{d+3}$.

Finally, $17B_d\ge18\cdot2^{d+2}-136$ by division with remainder. Hence
\begin{equation}\label{eq:grid-gap}
 17(B_d-A_d)\ge2^{d+2}-153d-646.
\end{equation}
The right side is positive at $d=9$ and increases thereafter. This proves~\eqref{eq:grid}.
\end{proof}

\begin{corollary}[A 92-vertex counterexample]\label{cor:grid-small}
The graph $J_9$ in Figure~\ref{fig:grid-spiral} has $92$ vertices, $493$ edges and diameter $10$. It satisfies
\[
 \peb_2(J_9)\le 2{,}159 < 2{,}161 \le \peb(J_9,E_9)\le\peb(J_9,2).
\]
\end{corollary}
\begin{proof}
Here $u_9=240$. The $2{,}160$ pebbles on the nine sources have initial weight $4{,}080<4{,}096$, while $A_9=2{,}159$.
\end{proof}

\input{j9-figure}
\needspace{11\baselineskip}

\begin{theorem}[Separation on the nine-source graphs]\label{thm:grid-growth}
For $d\ge10$ the additive gap $\peb(J_d,E_d)-\peb_2(J_d)$ is at least $2^{d-4}$. Moreover,
\[
 \liminf_{d\to\infty}\frac{\peb(J_d,E_d)}{\peb_2(J_d)}
 \ge\frac{18}{17},\qquad
 \liminf_{d\to\infty}\frac{\peb(J_d,2)}{\peb_2(J_d)}
 \ge\frac{18}{17}>\frac{24}{23}.
\]
\end{theorem}
\begin{proof}
At $d=10$ we have $153d+646\le5\cdot2^{d-1}$, and doubling preserves the inequality. Hence $17(B_d-A_d)\ge 3\cdot2^{d-1}\ge17\cdot2^{d-4}$ by~\eqref{eq:grid-gap}. For the ratios, divide $A_d$ and $B_d$ by $2^{d+2}$. The linear and rounding terms vanish in the limit, so $B_d/A_d\to18/17$. The result follows from~\eqref{eq:grid}.
\end{proof}

\section{Further questions}\label{sec:context}

\begin{problem}[Smallest witnesses]\label{prob:min-order-diam}
For $t=2$, what is the minimum order of a graph violating the weak inequality~\eqref{eq:weak-target}? What is the minimum diameter? Determine the two minima separately for the strong inequality~\eqref{eq:strong-target} as well.
\end{problem}
Corollary~\ref{cor:grid-small} gives upper bounds of $92$ vertices and diameter $10$ for both versions. For $t=2$, Nahata~\cite{Nahata2026} reports no violations of either inequality in a search on three to nine vertices. The search was incomplete for seven, eight and nine vertices. Appozai~\cite[Paper~F]{Appozai2026} reports the weak bound for $t=2$ and diameter at most two. For distinct $X,Y$, equality $\peb(G,e_X+e_Y)=\peb_2(G)$ already violates the strong inequality.

\begin{problem}[Extremal ratio]\label{prob:ratio}
For $t\ge2$, put $R_t=\sup_G \peb(G,t)/\peb_t(G)$, where $G$ ranges over finite nonempty connected simple graphs. What is the exact value of $R_2$? How does $R_t$ depend on $t$?
\end{problem}
Theorem~\ref{thm:grid-growth} gives $R_2\ge18/17$. For an upper bound, $R_t\le t$ since $t$ disjoint supplies of $\peb_t(G)$ pebbles suffice, one for each requested pebble.

\begin{problem}[Graph classes]\label{prob:classes}
Does every connected bipartite graph satisfy~\eqref{eq:weak-target} for every nonzero demand? Does every connected planar graph? In each class, does the strong inequality~\eqref{eq:strong-target} hold?
\end{problem}

\needspace{6\baselineskip}
\section*{AI Declaration}
William Lundberg initiated and directed this research, with assistance from AI tools in developing the counterexample and its proof. The author takes full responsibility for this paper and its supplementary materials.

\begingroup
\small
\bibliographystyle{alpha}
\bibliography{references}
\endgroup

\end{document}